\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{fullpage,mathpazo,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,algorithm}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{fact}{Fact}
\newtheorem{question}{Open Question}
\crefname{fact}{Fact}{Facts}
\crefname{question}{Open Question}{Open Questions}
\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\setlist{itemsep=3pt,topsep=4pt,leftmargin=*}
\author{Nisarg Shah\\University of Toronto}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}{\LARGE\bfseries\@title\par}
\vspace{.6em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}\vspace{.3em}}
\makeatother

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\row}[1]{A_{#1,*}}
\title{The Arithmetic Exponent of Dynamic Determinant\\and Inverse under Column Updates Is 3/2}
\hypersetup{pdftitle={The Arithmetic Exponent of Dynamic Determinant and Inverse under Column Updates Is 3/2},pdfauthor={Nisarg Shah}}

\begin{document}
\maketitle
\begin{abstract}
In the dynamic determinant problem, we are given an $n\times n$ matrix. In each step, a column is replaced by an arbitrary vector, and we must report the new determinant before seeing the next update. We show that the optimal arithmetic exponent for this problem over every infinite field is $3/2$.

Our main contribution is an unconditional lower bound of $\Omega(n^{3/2})$ field operations per update for algebraic computation trees. It holds in expectation, amortized over arbitrarily long sequences of updates, even with arbitrary finite preprocessing, bounded error, and a promise that the matrix stays invertible. The same bound holds for maintaining the inverse of a matrix under column updates and queries to its rows, for which a lower bound with the same exponent was previously known only under a conjecture. The main step is to show that if a matrix $A$ is preprocessed and a matrix $Y$ is then revealed, a scalar query about a single row of $AY$ can cost as much as using a constant fraction of the entries of $Y$, unless a lot of work has already been done since $Y$ was revealed.

For the upper bound, we give a deterministic algorithm using $O_\varepsilon(n^{3/2+\varepsilon})$ field operations per update in the worst case for every $\varepsilon>0$. It works over every field, even if the matrix becomes singular.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

Suppose we know the determinant and the inverse of an $n\times n$ matrix $M$. If we add a vector $v$ to its $i$th column and write $e_i$ for the $i$th standard basis vector, then
\begin{equation}\label{eq:rankone}
 \det(M+ve_i\trans)=\det(M)\big(1+e_i\trans M^{-1}v\big).
\end{equation}
Thus, we can compute the new determinant in linear time. The difficulty is in preparing for the next update. Even if the new matrix is invertible, every entry of its inverse may have changed. How many field operations per update do we need if we only want to keep reporting the determinant?

This question has a natural tradeoff. We can save work on the current update by recording the change to the matrix and postponing the computation of the new inverse. Each subsequent update then becomes more expensive. After sufficiently many updates, it pays to process all the recorded changes together using fast rectangular matrix multiplication. \citet{San04} used this tradeoff for updates to single entries, and \citet{BNS19} extended it to column updates. With recent advances in rectangular matrix multiplication~\citep{Uzn26,ABZ26}, the balance point is at roughly $\sqrt n$ updates, with a cost of $n^{3/2+o(1)}$ per update. Could a different way of representing the information needed for future determinants do better? Could we at least do better if we only cared about the average cost?

\subsection{Our Results}\label{sec:results}

For algebraic computation trees over infinite fields, we answer both questions negatively, up to subpolynomial factors. In this model, we count field operations. The arithmetic exponent of a problem is the infimum of all $\alpha$ for which some algorithm uses $O(n^\alpha)$ field operations per update. \Cref{sec:model} gives the formal model.

\begin{theorem}\label{thm:main}
Over every infinite field, the optimal arithmetic exponent of maintaining the determinant of an $n\times n$ matrix under column updates is $3/2$, both amortized and in the worst case, even for randomized algorithms with arbitrary preprocessing.
\end{theorem}

The lower bound does not lose any lower-order factors. Every algorithm uses $\Omega(n^{3/2})$ field operations per update in expectation, amortized over arbitrarily long sequences of updates (\Cref{prop:lower}). It may preprocess the initial matrix for an arbitrary finite time and may answer each update incorrectly with probability at most $1/3$. The hard sequences depend on the algorithm, and consist only of invertible matrices. Over finite fields, where free tests would be too powerful, we prove the same lower bound for deterministic straight-line programs that work for all matrices (\Cref{prop:finite}).

The upper bound is deterministic. For every $\varepsilon>0$, our algorithm uses $O_\varepsilon(n^{3/2+\varepsilon})$ field operations per update in the worst case, after preprocessing that uses $O(n^3)$ field operations (\Cref{prop:upper}). It works over every field and for arbitrary matrices. If all the matrices are invertible, this bound already follows from the algorithm of \citet{BNS19} and the rectangular matrix multiplication bound of \citet{ABZ26}. For matrices that may become singular, \citet{BNS19} use a randomized reduction due to \citet{San07}. Our algorithm lets the matrix lose and regain rank without randomization.

The proof of the lower bound also applies to maintaining the inverse of an invertible matrix, where a query asks for a row of the current inverse.

\begin{corollary}\label{cor:inverse}
Over every infinite field, maintaining the inverse of an $n\times n$ matrix under column updates and row queries requires $\Omega(n^{3/2})$ amortized field operations per operation.
\end{corollary}

The algorithm of \citet{BNS19} uses $O_\varepsilon(n^{3/2+\varepsilon})$ field operations in the worst case for each column update and each row query, given the bound of \citet{ABZ26}. Hence, the arithmetic exponent of this problem is $3/2$ as well. For the worst-case cost of algorithms with polynomial-time preprocessing, \citet{BNS19} proved a lower bound with the same exponent, conditional on a conjecture about Boolean matrix--vector multiplication. They call it a major open problem whether amortization can lead to faster updates. \Cref{cor:inverse} is unconditional, and shows that amortization does not improve the exponent for algebraic computation trees over infinite fields. It does not settle the Boolean conjecture.

\subsection{Techniques}\label{sec:techniques}

\paragraph{A scalar query about a matrix product.} We start with an arbitrary $m\times m$ matrix $A$. After preprocessing $A$, the algorithm receives an $m\times t$ matrix $Y$, and is then asked for $\row{i}Yx$, where $\row{i}$ is the $i$th row of $A$ and $x$ is a vector of length $t$. A column update implements this query using~\eqref{eq:rankone}. The algorithm could prepare all of $AY$ before it knows $i$. Alternatively, it could wait for $i$ and use all $mt$ entries of $Y$ to answer the query.

\paragraph{Rows stay independent.} We treat the entries of $A$, $Y$, and $x$ as independent variables, and show that suitable values from the field behave in the same way. If the algorithm has used far fewer than $m^2$ field operations since receiving the first column of $Y$, we show that a typical row of $A$ still has $\Omega(m)$ algebraically independent entries over the field generated by the old data used so far. Once the query arrives, we give the algorithm all the old data for free. Even then, each independent entry of the requested row forces it to use a separate piece of information about each column of $Y$. The factor of $t$ comes from the freedom to choose the new vector $x$, although only one scalar is returned (\Cref{lem:span}).

\paragraph{Many queries to the same matrix.} We use this argument for $t$ queries on the same $Y$, taking $m=t^2$. Work done for one query can prepare information that helps with later queries. We therefore measure the remaining independence anew before every query, and charge all the work that could have reduced it. We can then replace $Y$ and repeat the argument, treating the entire previous computation as preprocessing. This gives an amortized bound.

\paragraph{Handling singular matrices.} The identity~\eqref{eq:rankone} needs an inverse even though we only report the determinant. To avoid this requirement, our algorithm stores a change of basis on both sides of a recent matrix. In these bases, the matrix consists of an identity block and a zero block. A large zero block certifies that the determinant is still zero, and a small zero block can be handled together with the recent updates.

\paragraph{Confining the change of rank.} When we move to a more recent matrix, its rank may differ. Computing the new bases from scratch would be too expensive. We show that the transformations that restore the two blocks differ from the identity by matrices of rank $O(\sqrt n)$. Consequently, a constant number of rectangular matrix products suffice to update all the stored data (\Cref{lem:rebuild}).

\subsection{Related Work}\label{sec:related}

\paragraph{Algebraic lower bounds.} We use the history-dependent algebraic computation trees of \citet{FHM01}. In this model, they prove a linear worst-case lower bound for dynamic determinant under updates to single entries. For symmetric real matrices, where each update changes a row and the corresponding column, \citet{FS11} prove quadratic worst-case lower bounds for distinguishing two possible ranks, both deficient, and for testing whether a coefficient in the middle of the characteristic polynomial vanishes. Unlike in our lower bounds, zero tests and inequality tests are charged in their model, and no other tests are allowed. The latter bound depends on the distance of the coefficient from both ends, and gives no lower bound for the determinant.

\paragraph{Dynamic matrix inverse.} For every $\gamma\in[0,1]$, the algorithm of \citet{BNS19} uses $O(n^{1+\gamma}+n^{\omega(1,1,\gamma)-\gamma})$ field operations per column update, up to subpolynomial factors, where $\omega(1,1,\gamma)$ is the exponent of multiplying an $n\times n$ matrix by an $n\times n^\gamma$ matrix. This gave $O(n^{1.529})$ with the rectangular matrix multiplication bounds of the time, and gives exponent $3/2$ with $\gamma=1/2$ and $\omega(1,1,1/2)=2$. For column updates and row queries, they also note a trivial lower bound of $\Omega(n^{\omega-1})$, where $\omega$ is the exponent of square matrix multiplication. Since $\omega\le9/4$~\citep{ABZ26}, its exponent is at most $5/4$. Besides the conditional lower bound mentioned above, they give a conditional worst-case lower bound for the determinant under updates to single entries, again for polynomial-time preprocessing, that matches their algorithm for such updates. This bound also applies to column updates, but its exponent is smaller than $3/2$.

\paragraph{Multiphase problems.} Our hard instances reveal their data in the same order as the multiphase problem of \citet{Pat10}, in which sets $S_1,\ldots,S_k$ are given for preprocessing, followed by a set $T$ and then an index $i$, and we must decide whether $S_i$ and $T$ are disjoint. The conjecture of \citet{BNS19} for column updates also concerns a problem with three phases: a matrix is given for preprocessing, followed by a second matrix and then an index selecting a column of the second matrix, and we must return the product of the first matrix and this column. They also state a variant with many queries to the same second matrix, whose hardness would imply lower bounds on the average cost over the corresponding sequence of operations, but do not conjecture that it is hard. Our instances also have many queries to the same matrix $Y$. However, the index selects a row of the preprocessed matrix, and an additional vector $x$ reduces the answer to a single scalar.

\paragraph{Cell-probe lower bounds.} For updates to single entries over prime fields of size $\Theta(n)$, \citet{Ko26} proves that the maximum of the worst-case update time and the expected query time for dynamic determinant is $\Omega((\log n/\log\log n)^2)$ in the zero-error cell-probe model with words of $\Theta(\log n)$ bits. Our lower bound counts field operations over infinite fields instead, and uses the ability to change a whole column in one update.

\paragraph{Rectangular matrix multiplication.} \citet{Ope26} proved that the exponent of square matrix multiplication over the complex numbers is at most $9/4$. \citet{Uzn26} extended the analysis to rectangular matrices and obtained $\omega(1,1,1/2)=2$ in characteristic zero. \citet{ABZ26} proved these bounds over every field. We use only the bound for $\gamma=1/2$, as a black box (\Cref{fact:rect}).

\section{Model}\label{sec:model}

\paragraph{The problems.} Let $\F$ be a field, and write $[m]=\{1,\ldots,m\}$. In the \emph{dynamic determinant} problem, a matrix $M\in\F^{n\times n}$ is given for preprocessing. Each \emph{column update} reveals an index $i\in[n]$ and a vector in $\F^n$, which replaces the $i$th column of $M$. The algorithm must report $\det M$ before the next update is revealed. In the \emph{dynamic matrix inverse} problem, $M$ is promised to be invertible at all times. In addition to column updates, there are \emph{row queries}. A row query reveals an index $i\in[n]$, and the algorithm must report the $i$th row of $M^{-1}$ before the next operation is revealed. An \emph{operation} is a column update or a row query. A sequence of operations is \emph{legal} if it satisfies the promise of the problem, if there is one.

\paragraph{Computation.} We use the history-dependent algebraic computation trees of \citet{FHM01}, with the following conventions. The data structure may retain any number of field elements. A \emph{gate} takes at most two available elements and computes their sum, difference, product, or quotient, with a nonzero divisor in the last case. Field constants, copying, and access to stored values are free. For the lower bounds, even tests with arbitrary finite sets of outcomes are free. A test can select a branch, and hence a stored value or a constant on that branch. Only a gate can create a new numerical value from its operands. Our algorithm uses only zero tests, and counting them as well does not change its stated cost.

An algorithm consists of one finite tree for each dimension and each number of operations, which describes the entire computation, including preprocessing. These trees may be nonuniform. A randomized algorithm also has a random tape of finite support for each tree. For each fixed legal sequence and each answer in it, the probability that the answer is correct must be at least $2/3$. A deterministic algorithm must always be correct.

\paragraph{Cost and exponents.} We count gates and exclude the preprocessing. The worst-case cost of an algorithm in dimension $n$ is the largest number of gates it uses to process a single operation. Its amortized cost is at most $c(n)$ if, for every $n$, there is a constant $C_n$ such that the expected number of gates used on every legal sequence of $k$ operations is at most $c(n)k+C_n$ for every $k$. Thus, the amortized cost never exceeds the worst-case cost. The \emph{arithmetic exponent} of a problem, amortized or in the worst case, is the infimum of all $\alpha$ for which some algorithm has the corresponding cost $O(n^\alpha)$. We write $O_\varepsilon$ to hide a constant that may depend on $\varepsilon$ and on the field.

\paragraph{Rectangular matrix multiplication.} The upper bound relies on the following consequence of the bounds of \citet{ABZ26}, first obtained in characteristic zero by \citet{Uzn26}.

\begin{fact}\label{fact:rect}
Over every field and for every $\varepsilon>0$, a $p\times q$ matrix and a $q\times r$ matrix can be multiplied using $O_\varepsilon(n^{2+\varepsilon})$ field operations if two of $p,q,r$ are equal to $n$ and the third is equal to $\lceil\sqrt n\,\rceil$.
\end{fact}

By splitting into a constant number of products, the same bound holds if the third dimension is $O(\sqrt n)$.

\section{The Lower Bound}\label{sec:lower}

In this section, we prove \Cref{cor:inverse} and the following lower bound, which gives one direction of \Cref{thm:main}.

\begin{proposition}\label{prop:lower}
Over every infinite field, every randomized algorithm for dynamic determinant has amortized cost $\Omega(n^{3/2})$, even if all the matrices are promised to be invertible.
\end{proposition}

Until \Cref{sec:finite}, $\F$ is an infinite field. Over a finite field, free tests could reveal every value, and the problem would be trivial in our model. In \Cref{sec:finite}, we prove a lower bound over finite fields for algorithms that do not use tests.

\subsection{The Hard Instances}\label{sec:instances}

Fix a positive integer $t$ and put $m=t^2$. In the \emph{row-product problem}, a matrix $A\in\F^{m\times m}$ is given for preprocessing. The rest of the input arrives in \emph{epochs}. In each epoch, the algorithm receives a matrix $Y\in\F^{m\times t}$, followed by $t$ queries. A query reveals an index $i\in[m]$ and a vector $x\in\F^t$, and the algorithm must report $1+\row{i}Yx$ before any further input is revealed. We promise that $1+\row{i}Yx\ne0$ for every query. The model of \Cref{sec:model} applies, and the cost of an epoch is the number of gates used from its beginning until the beginning of the next epoch.

We embed this problem into matrices of dimension $n=2m+t$ of the form
\begin{equation}\label{eq:gadget}
 D(A,Y)=
 \begin{pmatrix}
  I_m&A&0\\
  0&I_m&Y\\
  0&0&I_t
 \end{pmatrix},
 \qquad
 D(A,Y)^{-1}=
 \begin{pmatrix}
  I_m&-A&AY\\
  0&I_m&-Y\\
  0&0&I_t
 \end{pmatrix}.
\end{equation}

\begin{lemma}\label{lem:reductions}
An algorithm for dynamic determinant that is only required to work for invertible matrices can process each epoch of the row-product problem using $3t$ column updates and no additional gates. An algorithm for dynamic matrix inverse can process each epoch using $t$ column updates, $t$ row queries, and at most $2t^2$ additional gates.
\end{lemma}
\begin{proof}
In both cases, the initial matrix is $D(A,0)$. At the beginning of an epoch, replace the last $t$ columns, one at a time, to install the new matrix $Y$. All the matrices encountered have the form in~\eqref{eq:gadget}, and hence have determinant one.

Consider a query with index $i$ and vector $x$. Let $v\in\F^n$ be the vector whose last $t$ entries are given by $x$ and whose other entries are zero. By~\eqref{eq:gadget}, the last $t$ entries of the $i$th row of $D(A,Y)^{-1}$ form the vector $\row{i}Y$. For dynamic determinant, replace column $i$ by $e_i+v$. By~\eqref{eq:rankone}, the new determinant is $1+\row{i}Yx$, which is the answer to the query and is nonzero by the promise. Then restore the column to $e_i$. An epoch thus uses $t+2t$ column updates. For dynamic matrix inverse, request the $i$th row of $D(A,Y)^{-1}$, and compute $1+\row{i}Yx$ from its last $t$ entries using $t$ multiplications and $t$ additions.

If the answers of the given algorithm are correct with probability at least $2/3$ each, then so are the answers to the queries.
\end{proof}

It remains to prove a lower bound for the row-product problem.

\subsection{Choosing the Inputs}\label{sec:generic}

We would like to treat all entries of $A$, all the matrices $Y$, and the vector $x$ of each query as algebraically independent variables. This requires some care. The field $\F$ could be the rationals, the algorithm could branch on arbitrary predicates, and it need only be correct with bounded probability. The following observation handles all three issues. A \emph{computation path} is the sequence of gates and test outcomes from the root of a tree to a leaf. It is \emph{realized} on an input if the algorithm follows it for some random tape. The \emph{input variables} are separate indeterminates for all entries of $A$, all the matrices $Y$, and all the vectors $x$.

\begin{lemma}\label{lem:specialization}
Fix an algorithm for the row-product problem and a number of epochs. There is a single choice in $\F$ of the values of all the input variables such that the following holds for every sequence of query indices. The input satisfies the promise. On every realized computation path, each value computed is the evaluation of a well-defined rational function in the input variables, and each correct answer to a query with index $i$ and vector $x$ is equal to $1+\row{i}Yx$ as a rational function.
\end{lemma}
\begin{proof}
For every sequence of query indices and every random tape, consider every computation path in the resulting finite tree, including preprocessing. On each path, fix all test outcomes and evaluate the gates symbolically on the input variables. Each available value is a rational function over $\F$. Stop a path immediately before any division by an expression that is identically zero.

Record the nonzero denominators of these rational functions and the nonzero numerators of all divisors. For each answer reached, subtract $1+\row{i}Yx$ from the symbolic answer, and record the numerator of the difference if it is nonzero. Also record the polynomials $1+\row{i}Yx$ themselves, which have constant term one.

The resulting list of nonzero polynomials is finite. Since $\F$ is infinite, their product is nonzero at some point with coordinates in $\F$. At this point, the promise is satisfied for every sequence of query indices. A realized path cannot reach a division by an identically zero expression, since the algorithm must be defined on legal inputs. By the choice of the point, an answer that is not symbolically equal to $1+\row{i}Yx$ is incorrect. We did not need to interpret any test on indeterminates.
\end{proof}

From now on, we fix the values given by \Cref{lem:specialization}. The execution on these values determines the computation path, and we apply field theory to the rational functions on that path.

\subsection{The Cost of a Scalar Query}\label{sec:scalar}

The following algebraic fact is responsible for the lower bound. Suppose that the vector of coefficients $a$ is known in full when the query arrives. Before the query, the only information about $Y$ that will be used consists of $s$ rational functions with coefficients from a smaller field $K$. How large must $s$ be?

\begin{lemma}\label{lem:span}
Let $K\subseteq L$ be fields and let $a=(a_1,\ldots,a_m)\in L^m$ be a row vector. Let $Y$ be an $m\times t$ matrix and $x$ a column vector of length $t$ whose entries are indeterminates, algebraically independent over $L$. If $h_1,\ldots,h_s\in K(Y)$ satisfy $aYx\in L(h_1,\ldots,h_s)(x)$, then
\[
 s\ \ge\ t\dim_K\operatorname{span}_K\{a_1,\ldots,a_m\}\ \ge\ t\trdeg_K K(a_1,\ldots,a_m).
\]
\end{lemma}
\begin{proof}
Let $W$ be the subspace of $K(Y)^{m\times t}$ spanned over $K(Y)$ by the gradients $\nabla_Yh_1,\ldots,\nabla_Yh_s$. Differentiation here is formal, with $L$ and the entries of $x$ held constant. By assumption, $aYx$ is a rational function of $h_1,\ldots,h_s$ with coefficients in $L(x)$. By the chain rule, its gradient $\nabla_Y(aYx)=(a_kx_j)_{k\in[m],j\in[t]}$ lies in the span of $W$ over $L(Y,x)$. Take any $w\in K(Y)^{m\times t}$ that is orthogonal to $W$ under the coordinate pairing. Then $\sum_{j=1}^tx_j\sum_{k=1}^mw_{kj}a_k=0$. Each inner sum lies in $L(Y)$, and $x_1,\ldots,x_t$ are algebraically independent over this field. Hence, each inner sum is zero.

Choose a $K$-basis $\lambda_1,\ldots,\lambda_d$ of the span of $a_1,\ldots,a_m$, and write $a=\sum_{\ell=1}^d\lambda_\ell v_\ell$ with $v_\ell\in K^m$. Consider the $d\times m$ matrix with rows $v_1,\ldots,v_d$. Its columns are the coordinate vectors of $a_1,\ldots,a_m$ in the chosen basis, and hence span $K^d$. Thus, the matrix has rank $d$, and $v_1,\ldots,v_d$ are linearly independent. Moreover, $\lambda_1,\ldots,\lambda_d$ remain linearly independent over $K(Y)$. Indeed, in any linear dependence, we can clear denominators to obtain coefficients in $K[Y]$ and then compare the coefficients of each monomial in the entries of $Y$, which are algebraically independent over $L$.

Consequently, for each $j\in[t]$, the $j$th column of $w$ is orthogonal to every $v_\ell$. Thus, every $w$ orthogonal to $W$ is also orthogonal to the $dt$ linearly independent matrices obtained by placing one $v_\ell$ in one column and zeros elsewhere. By nondegeneracy of the coordinate pairing, all of these matrices belong to $W$. Hence, $s\ge\dim W\ge dt$. Finally, $a_1,\ldots,a_m$ lie in $K(\lambda_1,\ldots,\lambda_d)$, which has transcendence degree at most $d$ over $K$. This gives the second inequality.
\end{proof}

The argument works in arbitrary characteristic. The chain rule is used only to place the gradient of $aYx$ in a span, and we never infer independence of differentials from algebraic independence.

\subsection{What Can the Data Structure Have Prepared?}\label{sec:prepared}

We now bound the cost of a query in terms of the work done earlier in the same epoch.

\begin{lemma}\label{lem:query}
Consider an execution on the values given by \Cref{lem:specialization}, stopped immediately before a query is revealed. Let $g$ be the number of gates used so far in the current epoch. There are integers $\rho_1,\ldots,\rho_m\in\{0,1,\ldots,m\}$, determined by the execution so far, such that $\sum_{i=1}^m\rho_i\ge m^2-2g$ and the following holds. If the query has index $i$ and the algorithm answers it correctly using $q$ further gates, then $2q+1\ge t\rho_i$.
\end{lemma}
\begin{proof}
Call a value \emph{old} if it was available before the current epoch. A copy of an old value is also old. Let $F_0$ be the field generated over $\F$ by the input variables of earlier epochs other than the entries of $A$, and by the vectors of earlier queries in the current epoch. Let $L=F_0(A)$ be the field obtained by adjoining all entries of $A$. All old values lie in $L$. Let $K$ be the field obtained by adjoining to $F_0$ precisely those old values that have been operands of gates in the current epoch so far. Then $F_0\subseteq K\subseteq L$. Since each gate has at most two operands, $\trdeg_{F_0}K\le2g$.

Every currently available value is either old or belongs to $K(Y)$, where $Y$ is the matrix of the current epoch. This follows by induction on the computation. The entries of $Y$, the vectors of earlier queries, and constants belong to $K(Y)$. If a gate has an old operand, this operand belongs to $K$ by definition, so the result of the gate belongs to $K(Y)$. A test that selects an old value only makes that value available. If the algorithm later uses it in a gate, it is counted among the generators of $K$.

For $i\in[m]$, set $\rho_i=\trdeg_KK(\row{i})$, which is at most $m$. The entries of $A$ are algebraically independent over $F_0$, so $\trdeg_{F_0}L=m^2$. By subadditivity and the tower law for transcendence degree,
\begin{equation}\label{eq:budget}
 \sum_{i=1}^m\rho_i\ \ge\ \trdeg_KL\ =\ m^2-\trdeg_{F_0}K\ \ge\ m^2-2g.
\end{equation}

Now, suppose that the next query has index $i$ and vector $x$, and is answered correctly using $q$ further gates. Let $h_1,\ldots,h_s$ be the distinct values available before the query that are not old and that are used as operands of these gates or returned directly as the answer. Then $s\le2q+1$, and $h_1,\ldots,h_s\in K(Y)$. The algorithm may also use old values that have never been used during the epoch. We account for these by allowing the entire field $L$. The only other values available are the entries of $x$ and constants. Hence, the answer belongs to $L(h_1,\ldots,h_s)(x)$. By \Cref{lem:specialization}, the answer is equal to $1+\row{i}Yx$ as a rational function, so $\row{i}Yx\in L(h_1,\ldots,h_s)(x)$. The entries of $Y$ and $x$ are algebraically independent over $L$. By \Cref{lem:span}, $s\ge t\rho_i$, and thus $2q+1\ge t\rho_i$. We do not need to include values that are only inspected by tests, because the rational functions on the realized path already take the outcomes of the tests into account.
\end{proof}

\subsection{Charging Work across an Epoch}\label{sec:charging}

The integers in \Cref{lem:query} do not depend on the index of the next query. A random index is therefore expensive on average, unless the algorithm has already used $\Omega(m^2)$ gates.

\begin{lemma}\label{lem:epoch}
Fix an algorithm for the row-product problem and a number of epochs. If the query indices are drawn independently and uniformly from $[m]$, and all other inputs are given by \Cref{lem:specialization}, then the expected cost of each epoch is at least $m^2/6-t/4$.
\end{lemma}
\begin{proof}
Fix an epoch and let $g$ be its cost. For $j\in[t]$, let $i_j$ be the index of its $j$th query, let $g_j$ be the number of gates used in the epoch before this query is revealed, and let $q_j$ be the number of further gates used until it is answered. Let $\rho^{(j)}_1,\ldots,\rho^{(j)}_m$ be the integers given by \Cref{lem:query} for this query. Conditional on the execution before the query is revealed, $i_j$ is uniform. By \Cref{lem:query}, $\E[\rho^{(j)}_{i_j}]\ge m-2\E[g_j]/m$.

For each fixed sequence of indices, the $j$th query is answered incorrectly with probability at most $1/3$. The same therefore holds for random indices. By \Cref{lem:query}, $2q_j+1\ge t\rho^{(j)}_{i_j}$ whenever the answer is correct. Since $\rho^{(j)}_{i_j}\le m$ and $g_j\le g$, we have
\[
 2\E[q_j]+1\ \ge\ t\left(\E\big[\rho^{(j)}_{i_j}\big]-\frac m3\right)\ \ge\ t\left(\frac{2m}3-\frac{2\E[g]}m\right).
\]
We now sum over $j\in[t]$. Since $\sum_{j=1}^tq_j\le g$ and $t^2=m$, we obtain $2\E[g]+t\ge2m^2/3-2\E[g]$, and hence $\E[g]\ge m^2/6-t/4$.
\end{proof}

This argument bounds the total cost of an epoch. It allows individual operations to be arbitrarily expensive, and thus gives an amortized bound.

\begin{proof}[Proof of \Cref{prop:lower,cor:inverse}]
For $n\ge3$, let $t$ be the largest integer with $2t^2+t\le n$, and pad the matrices in~\eqref{eq:gadget} with an identity block to obtain dimension $n$. Then $t=(1-o(1))\sqrt{n/2}$, and \Cref{lem:reductions} continues to hold.

Consider an algorithm for dynamic determinant and any number $N$ of epochs. Apply \Cref{lem:epoch} to the algorithm for the row-product problem given by \Cref{lem:reductions}. Some fixed sequence of query indices has expected total cost at least the average over random indices. We obtain a fixed sequence of $3tN$ column updates, with all matrices invertible, on which the expected number of gates is at least $N(m^2/6-t/4)$. Since $m=t^2$, this is at least $t^3/18-1/12$ gates per update. Since $N$ is arbitrary, the amortized cost is at least $t^3/18-1/12=(\sqrt2/72-o(1))n^{3/2}$, which proves \Cref{prop:lower}.

For dynamic matrix inverse, the same argument gives a fixed legal sequence of $2tN$ operations on which the expected number of gates, including the additional gates in \Cref{lem:reductions}, is at least $N(m^2/6-t/4)$. Excluding the additional gates leaves at least $N(m^2/6-t/4-2t^2)$. The amortized cost is therefore at least $t^3/12-t-1/8=\Omega(n^{3/2})$, which proves \Cref{cor:inverse}.
\end{proof}

\subsection{Finite Fields}\label{sec:finite}

In this section, $\F$ is a finite field. A \emph{deterministic straight-line program} for dynamic determinant is a deterministic algorithm that does not use tests. The gates that it uses to process an update may still depend on all the indices revealed so far, but not on any field elements. It must be correct for arbitrary matrices, including singular ones, and must never divide by zero. For such programs over a fixed finite field, where the gates depend only on the index of the current update, \citet{FHM01} prove a linear worst-case lower bound under updates to single entries.

\begin{proposition}\label{prop:finite}
Over every finite field, every deterministic straight-line program for dynamic determinant has amortized cost $\Omega(n^{3/2})$.
\end{proposition}
\begin{proof}
We use the row-product problem without the promise that $1+\row{i}Yx\ne0$. The matrices $D(A,Y)$ are still invertible, so the proof of \Cref{lem:reductions} applies to programs that work for arbitrary matrices. Consider the resulting straight-line program for the row-product problem. The gates that it uses depend only on the query indices. Fix all the matrices $Y$ of earlier epochs and all the vectors $x$ of earlier queries arbitrarily. Consider the time immediately before a query is revealed, and let $g$ be the number of gates used so far in the current epoch. As in \Cref{sec:prepared}, a value is old if it was available before the current epoch, and copies of old values are old. Each old value is now a function of $A$.

At most $2g$ old values have been operands of gates in the current epoch so far. Partition $\F^{m\times m}$ into classes according to the values of these operands as functions of $A$. There are at most $|\F|^{2g}$ classes, so some class $\mathcal S$ contains at least $|\F|^{m^2-2g}$ matrices. For $i\in[m]$, let $\rho_i$ be the dimension of the span of the $i$th rows of all the matrices in $\mathcal S$. Then $|\mathcal S|\le|\F|^{\rho_1+\cdots+\rho_m}$, and hence $\sum_{i=1}^m\rho_i\ge m^2-2g$. By induction on the computation, each value that is available before the query and is not old is the same function of the current matrix $Y$ for all $A\in\mathcal S$.

Suppose that the query has index $i$ and is answered using $q$ further gates. Let $h_1,\ldots,h_s$ be the values available before the query that are not old and that are used as operands of these gates or returned directly as the answer. Then $s\le2q+1$, and since there are no tests, the choice of these values does not depend on $A$, $Y$, or $x$. For $A\in\mathcal S$, the answer is determined by $A$, $x$, and the values $h_1(Y),\ldots,h_s(Y)$. Since the answer is $1+\row{i}Yx$ for every $x\in\F^t$, the matrix $A$ and the values $h_1(Y),\ldots,h_s(Y)$ determine $\row{i}Y$. Choose $\rho_i$ matrices in $\mathcal S$ whose $i$th rows are linearly independent. As $Y$ ranges over $\F^{m\times t}$, the products of these $\rho_i$ rows with $Y$ take all $|\F|^{t\rho_i}$ possible values, and they are determined by $h_1(Y),\ldots,h_s(Y)$. Hence $|\F|^s\ge|\F|^{t\rho_i}$, and therefore $2q+1\ge s\ge t\rho_i$.

Now, draw the query indices independently and uniformly from $[m]$. We repeat the calculation in the proof of \Cref{lem:epoch}, without the term for incorrect answers. If $g$ now denotes the cost of an epoch, we obtain $2\E[g]+t\ge m^2-2\E[g]$, and hence $\E[g]\ge(m^2-t)/4$. For any number $N$ of epochs, some fixed sequence of query indices has total cost at least $N(m^2-t)/4$, regardless of the other inputs. It uses $3tN$ column updates. The amortized cost is therefore at least $(t^3-1)/12$. Choosing $t$ and padding as in the proof of \Cref{prop:lower} gives the bound $\Omega(n^{3/2})$.
\end{proof}

The algorithm in \Cref{sec:upper} works over finite fields, but it is not a straight-line program, since it uses zero tests.

\section{A Deterministic Algorithm}\label{sec:upper}

In this section, we prove the following upper bound. Together with \Cref{prop:lower}, it proves \Cref{thm:main}.

\begin{proposition}\label{prop:upper}
Over every field and for every $\varepsilon>0$, there is a deterministic algorithm for dynamic determinant with worst-case cost $O_\varepsilon(n^{3/2+\varepsilon})$ after preprocessing that uses $O(n^3)$ field operations.
\end{proposition}

Set $b=\lceil\sqrt n\,\rceil$. We divide the updates into blocks of $b$ updates. The algorithm answers updates relative to a \emph{checkpoint}, which is the matrix at the end of a recent block, stored in convenient bases. Meanwhile, it prepares the next checkpoint. \Cref{alg:det} summarizes the stages. We describe how to answer updates in \Cref{sec:answer}, how to compute a new checkpoint in \Cref{sec:move}, and how to spread this computation over many updates in \Cref{sec:schedule}. Whenever elimination offers a choice of pivots, we take the first one in the order of the input.

\begin{algorithm}[t]
\caption{Maintaining the determinant under column updates}\label{alg:det}
\begin{description}[style=unboxed,leftmargin=1.2em,itemsep=2pt,topsep=2pt]
\item[Preprocess.] Compute the checkpoint data~\eqref{eq:check} of the initial matrix by elimination, and make this checkpoint active.
\item[Main loop.] For each block $k=1,2,\ldots$ of $b$ updates, perform the following stages.
\begin{description}[style=unboxed,leftmargin=1.2em,itemsep=2pt,topsep=2pt]
\item[Answer.] After each update, record its index and the difference between the new and the old column. If the active checkpoint has rank less than $n-2b$, report zero. Otherwise, extend the matrix $Z$ in~\eqref{eq:small} for the active checkpoint by one row and one column, and report $\kappa\det Z$.
\item[Rebuild.] If $k\ge2$, spread the computation of the checkpoint data at the end of block $k-1$ (\Cref{lem:rebuild}) evenly over the first $\lfloor b/2\rfloor$ updates of block $k$.
\item[Replay.] If $k\ge2$, during each of the remaining updates of block $k$, extend the matrix $Z$ for the new checkpoint using up to two of the recorded differences of block $k$, in order. Skip this stage if the new checkpoint has rank less than $n-2b$.
\item[Switch.] If $k\ge2$, make the new checkpoint active at the end of block $k$.
\end{description}
\end{description}
\end{algorithm}

\subsection{Answering Updates Relative to a Checkpoint}\label{sec:answer}

For a checkpoint matrix $C$ of rank $r$, we store invertible matrices $P,Q\in\F^{n\times n}$ and the additional data
\begin{equation}\label{eq:check}
 PCQ=D_r=\diag(I_r,0),\qquad R=QP,\qquad \kappa=(\det P\det Q)^{-1}.
\end{equation}
For the initial matrix, two-sided elimination and matrix multiplication compute these data using $O(n^3)$ field operations. We also keep the current matrix explicitly. After $\ell\le2b$ updates since the checkpoint, the current matrix is $M=C+XJ\trans$, where the $j$th column of $X$ is the new column at update $j$ minus the one it replaced, and the $j$th column of $J$ is the unit vector for its index. We store the indices themselves. The expression remains valid if a column changes many times, since its differences telescope.

Put $d=n-r$. If $d>2b$, then the rank of $M$ is at most $r+\ell<n$, and we report zero without forming any further matrix. Otherwise, let $B$ be the matrix formed by the last $d$ columns of $I_n$. We have
\[
 PMQ=I_n+[-B\ \ PX]\begin{pmatrix}B\trans\\J\trans Q\end{pmatrix}.
\]
For any $W_1$ and $W_2$ of compatible dimensions, $\det(I+W_1W_2)=\det(I+W_2W_1)$, which follows by eliminating either diagonal block in $\left(\begin{smallmatrix}I&W_1\\-W_2&I\end{smallmatrix}\right)$. Hence, we obtain
\begin{equation}\label{eq:small}
 \det M=\kappa\det Z,\qquad
 Z=\begin{pmatrix}
   0_{d\times d} & B\trans PX\\
   -J\trans QB & I_\ell+J\trans RX
 \end{pmatrix},
\end{equation}
where an empty square matrix has determinant one.

An update appends a row and a column to $Z$. For a new difference $v$ at index $i$, the top of the new column uses the last $d$ rows of $P$ applied to $v$, and the bottom uses the selected rows of $R$ applied to $v$, including row $i$. The new row on the old columns uses the last $d$ entries of row $i$ of $Q$ with a minus sign, and the products of row $i$ of $R$ with all earlier differences. Thus, we need $O(nb)$ field operations to form the new entries. Since $d+\ell\le4b$, recomputing $\det Z$ from scratch by elimination uses $O(b^3)$ field operations, whether or not $Z$ is singular. Both bounds are $O(n^{3/2})$.

\subsection{Computing a New Checkpoint}\label{sec:move}

It remains to obtain the new bases and their product quickly. Recomputing a rank decomposition on all $n$ coordinates would be too expensive. We confine the change of rank to at most $3b$ coordinates.

\begin{lemma}\label{lem:rebuild}
Given the data in~\eqref{eq:check} for a checkpoint $C$ and a block of $b$ updates with differences $X$ and indices $J$, we can compute the same data for $C'=C+XJ\trans$ using $O_\varepsilon(n^{2+\varepsilon})$ field operations for every $\varepsilon>0$.
\end{lemma}
\begin{proof}
First, compute $U=PX$ and $V=Q\trans J$, so that $PC'Q=D_r+UV\trans$. Forming $U$ uses one rectangular matrix product, and the columns of $V$ are transposed rows of $Q$. We seek invertible matrices $S,T\in\F^{n\times n}$ with $S(D_r+UV\trans)T=D_{r'}$, where $r'=\rank C'$, such that we can write each of $S-I_n$ and $T-I_n$ as a product of two matrices with inner dimension $O(b)$.

\paragraph{A row operation.} Consider a block of $k$ rows of an array with $b$ columns. By an invertible map on those rows, we can confine its nonzero rows to any specified $\min(k,b)$ positions. Indeed, find a basis of $c\le\min(k,b)$ rows for the row space of the block, and swap these rows into $c$ of the specified positions. For each remaining row, subtract the linear combination of the basis rows that represents it. The basis and all the coefficients can be computed by elimination using $O(kb^2+b^3)$ field operations.

The permutation moves at most $2b$ coordinates, so its difference from the identity can be factored using the coordinate vectors of these coordinates. The subtraction has the form $I-\Lambda H\trans$, where the columns of $H$ are the coordinate vectors of the $c$ positions of the basis rows and $H\trans\Lambda=0$. Its inverse is $I+\Lambda H\trans$. Thus, we have explicit factorizations with inner dimension $O(b)$ for the differences from the identity of these operations, their inverses, and their transposes. We also know their determinants, since the subtraction has determinant one. Applying any of them to an array with $b$ columns uses $O(nb^2)$ field operations.

\paragraph{Preserving the identity block.} In the first $r$ coordinates, we may apply an invertible matrix $G$ to the rows of $U$ provided that we apply $G^{-\mathsf T}$ to the rows of $V$. This multiplies the matrix $D_r+UV\trans$ on the left by $G$ and on the right by $G^{-1}$ in these coordinates, which preserves the identity block. In the remaining coordinates, we may act on $U$ and $V$ independently, since the corresponding diagonal block of $D_r$ is zero. We apply the row operation as follows.
\begin{enumerate}
\item In the first $r$ coordinates, confine the nonzero rows of $U$ to the last $\min(r,b)$ positions. Apply the required inverse transpose to $V$.
\item In the first $r-\min(r,b)$ coordinates, confine the nonzero rows of the transformed $V$ to the last $\min(r-\min(r,b),b)$ positions. The accompanying inverse transpose leaves $U$ unchanged, since it acts on zero rows.
\item In the last $n-r$ coordinates, independently confine the nonzero rows of $U$ and of $V$ to the first $\min(n-r,b)$ positions.
\end{enumerate}
The nonzero rows of both arrays now lie in the same interval of at most $3b$ coordinates, consisting of the last $\min(r,2b)$ coordinates of the identity block and the first $\min(n-r,b)$ coordinates of the zero block. Outside the square on this interval, the transformed matrix agrees with $D_r$. Form this square and reduce it by two-sided elimination, putting the pivots first. This uses $O(b^3)$ field operations. Since the square is immediately preceded by an identity block and followed by a zero block, the full matrix is now $D_{r'}$. The last two transformations differ from the identity only on this square, so their differences from the identity also have factorizations with inner dimension $O(b)$.

\paragraph{Updating the stored data.} We have applied a constant number of transformations. We can compose them in factored form using
\[
 (I+\Lambda_1H_1\trans)(I+\Lambda_2H_2\trans)-I=\Lambda_1H_1\trans+\big(\Lambda_2+\Lambda_1(H_1\trans\Lambda_2)\big)H_2\trans.
\]
This produces factorizations of $S-I_n$, $T-I_n$, and $TS-I_n$ using $O(nb^2+b^3)$ field operations, with inner dimension $O(b)$ throughout. The eliminations and swaps give $\det S$ and $\det T$. Set
\[
 P'=SP,\qquad Q'=QT,\qquad R'=R+Q(TS-I_n)P,\qquad \kappa'=\frac{\kappa}{\det S\det T}.
\]
Then $P'C'Q'=D_{r'}$, $R'=Q'P'$, and $\kappa'=(\det P'\det Q')^{-1}$. If $TS-I_n=\Lambda H\trans$, then the correction to $R$ is $(Q\Lambda)(H\trans P)$, and the corrections to $P$ and $Q$ have a similar form. Each new matrix therefore needs only a constant number of rectangular matrix products covered by \Cref{fact:rect} and $O(n^2)$ additional field operations. Since $nb^2+b^3=O(n^2)$, this gives the desired bound.
\end{proof}

\subsection{Worst-Case Cost}\label{sec:schedule}

\begin{proof}[Proof of \Cref{prop:upper}]
For $n=1$, the determinant is the only entry of the matrix. Suppose that $n\ge2$, so $b\ge2$. The initial checkpoint is active during the first two blocks. During block $k\ge3$, the active checkpoint is the matrix at the end of block $k-2$. Hence, there are at most $2b$ updates since the active checkpoint, as required in \Cref{sec:answer}, and the answers are correct by~\eqref{eq:small}.

For $k\ge2$, all the differences from block $k-1$ are known when block $k$ starts, and the checkpoint at the end of block $k-2$ is active. We spread the computation in \Cref{lem:rebuild} evenly over the first $\lfloor b/2\rfloor$ updates of block $k$, retaining the old data for answers. At least $\lceil b/2\rceil$ updates of the block remain. Replaying up to two recorded differences during each of them suffices to process all $b$ differences of block $k$ by the end of the block, since only one new difference is recorded per update. The new checkpoint is thus ready when it becomes active. This schedule does not require knowing when the sequence of updates ends.

Each update involves $O_\varepsilon(n^{2+\varepsilon}/b)$ field operations for rebuilding, $O(nb)$ for extending the two matrices $Z$, and $O(b^3)$ for computing the determinant. The worst-case cost is therefore $O_\varepsilon(n^{2+\varepsilon}/b+nb+b^3)=O_\varepsilon(n^{3/2+\varepsilon})$.
\end{proof}

\section{Open Questions}\label{sec:open}

Our bounds differ by a factor of $n^\varepsilon$ for arbitrarily small $\varepsilon>0$, which comes entirely from \Cref{fact:rect}. If all the products in \Cref{fact:rect} could be computed using $O(n^2)$ field operations, then our algorithm would use $O(n^{3/2})$ field operations per update.

\begin{question}\label{oq:tight}
Can we maintain the determinant of an $n\times n$ matrix under column updates using $O(n^{3/2})$ field operations per update?
\end{question}

Our hard instances change whole columns. For updates to single entries, the lower bound of \citet{FHM01} is linear, whereas the algorithm of \citet{BNS19} is superlinear and matches a conditional lower bound.

\begin{question}\label{oq:entry}
What is the arithmetic exponent of maintaining the determinant of an $n\times n$ matrix under updates to single entries?
\end{question}

\renewcommand{\bibfont}{\raggedright}
\bibliography{dynamic-determinant}
\end{document}